%% file: main.tex
\documentclass[11pt,a4paper]{article}
\usepackage[inner=29mm,outer=29mm,top=26mm,bottom=27mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,graphicx,booktabs,xcolor}
\usepackage{hyperref}
\definecolor{ink}{HTML}{142C42}
\definecolor{sea}{HTML}{00675D}
\definecolor{accent}{HTML}{994B15}
\hypersetup{colorlinks=true,citecolor=sea,linkcolor=sea,urlcolor=sea,
 pdfauthor={tloab},pdftitle={Eleven polygonal arcs force area greater than 0.24080}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\R}{\mathbb R}

\newcommand{\cF}{\mathcal F}
\newcommand{\conv}{\operatorname{conv}}

\newcommand{\low}{\operatorname{lo}}
\newcommand{\high}{\operatorname{hi}}
\newcommand{\code}[1]{\texttt{\small #1}}
\newcommand{\docdate}{24 December 2026}
\begin{document}
\begin{center}
{\footnotesize\sffamily\color{sea} CONVEX GEOMETRY
  \quad / \quad PREPRINT \quad / \quad \docdate\par}
\vspace{1.2em}
{\LARGE\bfseries\color{ink} Eleven polygonal arcs force area\\[3pt]
greater than \(\mathbf{0.24080}\) in Moser's\\[3pt]convex worm problem\par}
\vspace{0.9em}
{\large tloab\par}
\vspace{0.15em}
{\small\color{ink!75} Independent Researcher\par}
\vspace{0.35em}
{\small\url{https://github.com/phainon-commits/moser-worm-eleven-lower}\par}
\end{center}

\begin{abstract}
We give eleven explicit polygonal arcs of length one. For every choice
of independent plane isometries, including reflections, their joint
convex hull has area uniformly greater than \(301/1250\). This proves
a strict lower bound for the infimum area of a convex universal cover.
Four arcs determine a decomposition into \(26\,009\) residual boxes.
In each box we may select a different one of seven rational trapezoidal
arcs. We eliminate its translation by a three-contact identity, or keep
the translation and localize its rotation in chord coordinates.
A finite certificate checks both the coverage of the parameter domain
and the strict inequalities excluding its parts. We describe the
geometric reductions, the certificate, and its implementation in Lean~4.
\end{abstract}

\input{statement}
\input{atlas}
\input{geometry}
\input{prices}
\input{verification}

\input{references}
\end{document}

%% file: statement.tex
\section{The finite problem}

A universal cover for unit arcs contains an isometric copy of every
continuous rectifiable plane curve of length one. We write \(\alpha\)
for the infimum of the areas of convex universal covers. Each arc may
be translated, rotated and reflected independently. For a finite list
\(\cF=(\gamma_1,\ldots,\gamma_m)\) of such arcs put
\[
 \mu(\cF)=\inf_{g_1,\ldots,g_m\in\operatorname{Isom}(\R^2)}
  \left|\conv\left(\bigcup_{i=1}^{m}g_i(\gamma_i)\right)\right|.
\]
Here a curve in a set expression denotes its trace and vertical bars
denote area. Every convex universal cover contains at least one such
hull, so \(\mu(\cF)\leq\alpha\).

\begin{theorem}\label{thm:main}
The eleven polygonal arcs in Section~\ref{sec:family} satisfy
\[
       \boxed{\quad \frac{301}{1250}=0.24080<\mu(\cF)\leq\alpha .\quad}
\]
The same strict lower bound holds if the cover must contain a copy of
every function \([0,1]\to\R^2\) with total variation at most one.
\end{theorem}

The last assertion follows by restriction to unit arcs. For earlier
finite-family estimates see Khandhawit, Pagonakis and
Sriswasdi~\cite{KPS}. Keller~\cite{Keller} proved \(\alpha\geq0.239\)
in Lean using four arcs. With reflections allowed, Choi's
Table~1~\cite{Choi} also lists preprint lower bounds \(0.2397\)
by Efe~\cite{Efe} and \(0.24\) by Ren and Zheng~\cite{RenZheng}.
We quote these two figures as reported there. Tomar~\cite{Tomar}
treats orientation-preserving motions, for which a zigzag and its
mirror image can impose different constraints.

We keep Keller's four base arcs and add seven more. For each box of
base placements we need only \emph{one} additional arc for which
\emph{every} placement fails throughout that box. The choice may
change between boxes, keeping the calculation in at most sixteen real
coordinates. One may not combine complementary angular exclusions
for different arcs. The proof is independent of the earlier comparison
of four and five arcs~\cite{Five}.

\section{The eleven arcs}\label{sec:family}

\begin{figure}[ht]
\centering
\input{arcs}
\caption{The four base arcs and one of the seven additional arcs.
All five drawings use the same scale. Only the traversed segments are shown.}
\label{fig:family}
\end{figure}

The segment \(L\) joins \((-1/2,0)\) to \((1/2,0)\).
The two segments of \(T\) run from the left base vertex of an equilateral
triangle of side \(1/2\) to the apex and then to the right base vertex.
The three segments of \(U\) have length \(1/3\) and directions
\(0,11\pi/24,11\pi/12\). Both \(T\) and \(U\) are centred at the
arithmetic mean of their vertices. With \(s=\sqrt{8745}/1024\), the
zigzag \(C\), in traversal order, has vertices
\[
 (-7/16,0),\quad (-49/128,s),\quad (49/128,-s),\quad (7/16,0).
\]
Its consecutive lengths are \(109/1024,806/1024,109/1024\).
For the area calculations we distinguish the order of traversal from
the counterclockwise order of vertices of a hull.

For \(0<a<1/2\) and \(0<t<1\) put
\[
 u=\frac12-a,\qquad v=u+a\frac{1-t^2}{1+t^2},\qquad y=\frac{at}{1+t^2}.
\]
The arc \(W(a,t)\) joins, in order,
\[
               (-v,-y),\quad(-u,y),\quad(u,y),\quad(v,-y).
\]
The identity \((1-t^2)^2+4t^2=(1+t^2)^2\) gives the successive lengths
\(a,1-2a,a\). Reflection about the vertical axis preserves the trace.
All seven choices in Table~\ref{tab:arcs} therefore have rational
vertices and require only rotations and translations once \(L\) is fixed.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Certificate name & \(a\) & \(t\) & Residual boxes assigned\\
\midrule
\code{W2}             & \(2/5\) & \(7/10\) & \(1\,714\)\\
\code{W514}           & \(5/14\) & \(6/7\) & \(78\)\\
\code{W7}             & \(7/17\) & \(31/45\) & \(16\)\\
\code{W720}           & \(7/20\) & \(7/9\) & \(15\)\\
\code{W926}           & \(9/26\) & \(11/12\) & \(74\)\\
\code{Q48x137x53x60}  & \(48/137\) & \(53/60\) & \(1\)\\
\code{S57x167x159x169}& \(57/167\) & \(159/169\) & \(10\)\\
\midrule
Four base arcs alone & & & \(24\,101\)\\
\bottomrule
\end{tabular}
\caption{The allocation of \(26\,009\) physical boxes in the discovery
certificate. The counts describe this allocation only. They do not
establish that any particular arc is indispensable.}
\label{tab:arcs}
\end{table}

Write \(P\) for the joint hull and \(b=301/1250\). In Sections~\ref{sec:atlas}
to~\ref{sec:replay} we derive a contradiction from \(|P|\leq b\).
Section~\ref{sec:strict} explains why this gives a strict inequality for
the infimum. The proof does not require a conjecture about strict
growth of the minimum hull area on adjoining any specified fifth arc.

%% file: arcs.tex
\begingroup\setlength{\unitlength}{1pt}\begin{picture}(404,57)
\color{sea}
\put(6.500,35.000){\rotatebox{0.00000}{\makebox[0pt][l]{\smash{\rule[-.7pt]{69.0000pt}{1.4pt}}}}}
\color{ink}
\put(6.500,35.000){\circle*{3.3}}
\put(75.500,35.000){\circle*{3.3}}
\put(41,6){\makebox(0,0){\small\(\displaystyle L\)}}
\color{sea}
\put(104.750,20.061){\rotatebox{60.00000}{\makebox[0pt][l]{\smash{\rule[-.7pt]{34.5000pt}{1.4pt}}}}}
\put(122.000,49.939){\rotatebox{-60.00000}{\makebox[0pt][l]{\smash{\rule[-.7pt]{34.5000pt}{1.4pt}}}}}
\color{ink}
\put(104.750,20.061){\circle*{3.3}}
\put(122.000,49.939){\circle*{3.3}}
\put(139.250,20.061){\circle*{3.3}}
\put(122,6){\makebox(0,0){\small\(\displaystyle T\)}}
\color{sea}
\put(179.999,20.622){\rotatebox{0.00000}{\makebox[0pt][l]{\smash{\rule[-.7pt]{23.0000pt}{1.4pt}}}}}
\put(202.999,20.622){\rotatebox{82.50000}{\makebox[0pt][l]{\smash{\rule[-.7pt]{23.0000pt}{1.4pt}}}}}
\put(206.001,43.425){\rotatebox{165.00000}{\makebox[0pt][l]{\smash{\rule[-.7pt]{23.0000pt}{1.4pt}}}}}
\color{ink}
\put(179.999,20.622){\circle*{3.3}}
\put(202.999,20.622){\circle*{3.3}}
\put(206.001,43.425){\circle*{3.3}}
\put(183.785,49.378){\circle*{3.3}}
\put(193,6){\makebox(0,0){\small\(\displaystyle U\)}}
\color{sea}
\put(239.812,35.000){\rotatebox{59.08529}{\makebox[0pt][l]{\smash{\rule[-.7pt]{7.3447pt}{1.4pt}}}}}
\put(243.586,41.301){\rotatebox{-13.41758}{\makebox[0pt][l]{\smash{\rule[-.7pt]{54.3105pt}{1.4pt}}}}}
\put(296.414,28.699){\rotatebox{59.08529}{\makebox[0pt][l]{\smash{\rule[-.7pt]{7.3447pt}{1.4pt}}}}}
\color{ink}
\put(239.812,35.000){\circle*{3.3}}
\put(243.586,41.301){\circle*{3.3}}
\put(296.414,28.699){\circle*{3.3}}
\put(300.188,35.000){\circle*{3.3}}
\put(270,6){\makebox(0,0){\small\(\displaystyle C\)}}
\color{sea}
\put(341.653,22.034){\rotatebox{69.98404}{\makebox[0pt][l]{\smash{\rule[-.7pt]{27.6000pt}{1.4pt}}}}}
\put(351.100,47.966){\rotatebox{0.00000}{\makebox[0pt][l]{\smash{\rule[-.7pt]{13.8000pt}{1.4pt}}}}}
\put(364.900,47.966){\rotatebox{-69.98404}{\makebox[0pt][l]{\smash{\rule[-.7pt]{27.6000pt}{1.4pt}}}}}
\color{ink}
\put(341.653,22.034){\circle*{3.3}}
\put(351.100,47.966){\circle*{3.3}}
\put(364.900,47.966){\circle*{3.3}}
\put(374.347,22.034){\circle*{3.3}}
\put(358,6){\makebox(0,0){\small\(\displaystyle W(2/5,7/10)\)}}
\end{picture}\endgroup

%% file: atlas.tex
\section{From arbitrary positions to 106 boxes}\label{sec:atlas}

\subsection{Width, diameter and the choice of representatives}

Assume throughout this section that \(|P|\le b\). Fix \(L\) by applying
the inverse of its isometry to the entire configuration. If \(P\)
contains a segment of length \(\ell\), then
\[
       \ell\, w_\perp(P) \leq 2|P|.
\]
Indeed, the two triangles with that base and vertices at the extreme
perpendicular projections are contained in \(P\) and have disjoint
interiors. Applying this first to \(L\) and then to a diameter gives
\begin{equation}\label{eq:diam}
 w_y(P)\leq 2b,\qquad
 \operatorname{diam}(P)\leq \frac{8b}{\sqrt3}
       \leq D:=\frac{11122075585669}{10^{13}} .
\end{equation}
Here every projection of the equilateral triangle has length at least
\(\sqrt3/4\). The rational comparison follows by squaring. Comparison
with the more distant endpoint of \(L\) now gives
\(|p_x|\leq D-1/2\) and \(|p_y|\leq 2b\) for every \(p\in P\).

We need only the vertex sets. A reflection of the triangle has the
same vertex set as a rotation. Reversing the traversal of \(U\) changes
the signs of its successive turns, so a reflected copy can also be
represented by a rotation after reversal. The half-turn symmetry of
\(C\) reduces its angular period to \(\pi\). We keep a sign
\(\sigma=\pm1\) multiplying the local vertical coordinates of \(C\).

Let \(\theta_T,\theta_U,\theta_C\) be the angles of the base of the
triangle, the first link of \(U\), and the long horizontal chord of
\(C\), respectively. By a half-turn of the plane and a reflection
preserving \(L\), using reversal of \(U\) when necessary, the direction
of its middle link can be chosen to be \(-\psi\), where
\(0\leq\psi\leq\pi/2\). Thus \(\theta_U=37\pi/24-\psi\) modulo \(2\pi\).
For \(T\) reduce modulo \(2\pi/3\) and for \(C\) modulo \(\pi\).

\begin{lemma}\label{lem:windows}
With \(r=251467/10^6\) and \(d=4082899/125000\), one can choose
representatives satisfying
\[
\begin{aligned}
 \theta_T &\in [-r,r]\cup [\pi/3-r,\pi/3+r],\\
 \psi &\in [0,d^\circ]\cup [(97.5-d)^\circ,90^\circ],\\
 \theta_C &\in [-3/5,3/5].
\end{aligned}
\]
Angles without a degree sign are in radians.
\end{lemma}

\begin{proof}
Write \(\delta\in[0,\pi/6]\) for the smallest angle between a triangle
edge and the horizontal. Its vertical width
\((\sqrt3\cos\delta+\sin\delta)/4\) is increasing on that interval.
At \(r\) it already exceeds \(2b\). The first two links of \(U\) give
a chord of vertical projection of magnitude
\[
 \frac23\cos(11\pi/48)\sin(\psi+11\pi/48).
\]
This is greater than \(2b\) at \(d^\circ\) and at
\((97.5-d)^\circ\), and at least as large between them.
The chord of length \(7/8\) in \(C\) gives
\(7|\sin\theta_C|/8\leq2b\), whereas \(7\sin(3/5)/8>2b\).
These strict rational comparisons with trigonometric values are proved
in the module \code{Eleven.Normalize.Angles}.
\end{proof}

\subsection{Angular and physical coverage}

There are eight starting cases, from the two windows for each of
\(T,U\) and the two signs of \(C\). Atlas entries may be used directly
or after an additional symmetry of the whole configuration. The latter
acts on the data by
\[
 (\theta_T,\theta_U,\theta_C,\sigma)\longmapsto
 (k\pi/3-\theta_T,37\pi/12-\theta_U,-\theta_C,-\sigma),
 \qquad k\in\{0,2\}.
\]
It is the reflection about the vertical axis, with the changes of
representative discussed above. The seven extra arcs must undergo this
same change of coordinates. Their own reflection symmetry keeps the
rotation-only description valid.

A first finite subdivision places every resulting angle triple in
one of 85 angular domains. Its endpoints are affine functions of
\(\pi\) with rational coefficients. To certify an inequality between
two of these functions it suffices to check both endpoints of an
enclosure of \(\pi\). Each split covers the parent by two closed
slabs, and each terminal verifies containment in an allowed domain.
Some domains omit \(C\), in which case we use only necessary conditions
from the remaining points. The same test of containment, now with
rational coordinate endpoints, subdivides the physical domain associated
with an angular entry among the 106 initial boxes. Thus overlaps at
window boundaries need no convention about which side owns the point.

Here is the coordinate construction. In each active group \(T,U,C\)
let \(o\) denote the rational reference angle, let
\(\tau=\theta-o\), and let \(v\) be a centred vertex already rotated
by \(o\). If \(p\) is the translation of the group and \(\bar p\)
its reference translation, the exact vertex is
\begin{equation}\label{eq:affine}
     (\bar p+v) + (\sin\tau)Jv + (p-\bar p) + (\cos\tau-1)v,
     \qquad J(x,y)=(-y,x).
\end{equation}
The four physical coordinates of the group are
\((\sin\tau,p_x-\bar p_x,p_y-\bar p_y,\cos\tau-1)\).
The inactive group, if any, gets four zeros. We verify
\(|\tau|\leq1/5\) on each of the active domains.

To justify the tighter translation windows, use the bound for
\(\langle n,p\rangle\) from~\eqref{eq:diam}, where \(n\) is a signed
coordinate unit vector. If a particular vertex relative to its group
centre projects at least \(s>0\) in direction \(n\) at both endpoint
angles, subtract \(s\) from that bound. This works throughout the
interval. For \(l<\theta<u\) with \(u-l<\pi\) one has the identity
\[
 R_\theta=
 \frac{\sin(u-\theta)}{\sin(u-l)}R_l+
 \frac{\sin(\theta-l)}{\sin(u-l)}R_u .
\]
Both coefficients are nonnegative and their sum is at least one by
the sine addition formula. A singleton interval needs only its endpoint.
The endpoint checks use the same vertex at the two ends, with the
additional guard \(u-l\leq1\) in radians.

\subsection{Transferring to integer data}

All stored physical box endpoints are in units of \(1/G\), where \(G=10^{22}\).
The two columns in~\eqref{eq:affine} multiplying the translation
are exact. For the remaining columns and the constant term we enclose
the differences from the stored coefficients by rational intervals.
For a rational argument \(q\) the Taylor series of \(e^{iq}\) truncated after
degree 55 has error at most
\[
 2\,\frac{|q|^{56}}{56!}\quad\text{if}\quad |q|/57\leq1/2.
\]
This follows by comparing the tail to a geometric series.
Apply the estimate at \(q/4\) to both coordinates and add the two
error bounds. Checking the sign of \(\sin(q/4)-\cos(q/4)\) at two
rational values of \(q\) near \(3.14\) then brackets \(\pi\) to
width \(10^{-40}\). The partition
comparisons mentioned earlier need only a coarser enclosure.
The actual coordinate error is bounded by adding the three coefficient
errors with interval multipliers \(1,[-1/5,1/5],[-1/5,1/5]\).
In particular the residual check uses an enclosure of both
\(\sin\tau\) and \(\cos\tau-1\).

Every model vertex is within \(2/G\) of the true vertex in each
coordinate. Consequently we can use a single convex set
\[
        K=P+[-2/G,2/G]^2,\qquad B=2b+40/G .
\]
It contains both the model vertices and the exact extra arcs. The
sweeping argument in Section~\ref{sec:continuous-area} gives
\(2|K|\leq B\). Equation~\eqref{eq:diam} gives
\(w_x(K)\leq D+4/G<1.112208\) and \(w_y(K)\leq 2b+4/G<B\).
No assumption of independence between coefficient errors is required.

%% file: geometry.tex
\section{Continuous area inequalities and chart reduction}
\label{sec:continuous-area}

For planar vectors let \(\det(u,v)=u_xv_y-u_yv_x\). For an open chain
\(Q=(q_0,\ldots,q_m)\), write
\[
 A(Q)=\frac12\sum_{j=0}^{m-1}\det(q_j,q_{j+1}).
\]
For a closed chain we use the same notation, with the starting vertex repeated
at the end. The polynomial rows below use \(2A(Q)\). The convention for
counterclockwise polygons makes their area contributions positive.

\subsection{Triangle and quadrilateral inequalities}

\begin{lemma}[Three or four points]
\label{lem:short-area}
If \(a,b,c,d\in K\) and \(K\) is convex, then
\[
 \lvert 2A(a,b,c,a)\rvert\leq 2|K|,
 \qquad
 \lvert 2A(a,b,c,d,a)\rvert\leq 2|K|.
\]
The points can coincide and the quadrilateral can cross itself.
\end{lemma}

\begin{proof}
The first identity is the triangle formula
\(2A(a,b,c,a)=\det(b-a,c-a)\). The triangle lies in \(K\).
For the quadrilateral, expansion gives
\(2A(a,b,c,d,a)=\det(c-a,d-b)\). If \(a=c\) this is zero.
Otherwise use the line through \(a,c\) and set
\(H_b=\det(c-a,b-a)\), \(H_d=\det(c-a,d-a)\).
The doubled areas of the two triangles with base \(ac\) are
\(\lvert H_b\rvert\) and \(\lvert H_d\rvert\).
When the heights have the same weak sign, their absolute difference is
at most the larger absolute height. For opposite signs the two triangles
intersect only on the base line, so the sum of their areas is at most
\(|K|\). In both cases \(\lvert H_d-H_b\rvert\leq 2|K|\).
\end{proof}

\subsection{Two chains ordered at intervals of two vertices}

\begin{lemma}[Two-step projection]
\label{lem:two-step-area}
Let \(Q_1,Q_2\) be finite chains in a convex set \(K\) with common
starting and ending points. Suppose there is a nonzero vector \(d\) such
that in each chain \(Q_i=(q_0,\ldots,q_{m_i})\) we have
\[
 \langle d,q_j\rangle\leq \langle d,q_{j+2}\rangle
 \qquad(0\leq j\leq m_i-2).
\]
Then \(\lvert A(Q_1)-A(Q_2)\rvert\leq |K|\).
\end{lemma}

\begin{proof}
Use the coordinates
\[
 x(q)=\langle d,q\rangle,
 \qquad
 y(q)=\frac{\det(d,q)}{\|d\|^2}.
\]
The change of coordinates has determinant one. Prepend to both chains any
vertex attaining the least projected coordinate among their combined
vertices, and append any vertex attaining the greatest. Each new two-step
comparison follows from the corresponding extremum. Since the extra edges
are common to the two chains, their contributions cancel. If all the projected
coordinates coincide, both sums telescope in the ordinate and have the
same value. Otherwise subdivide the common projection interval at all
distinct vertex abscissas.

Fix a resulting slab \([\ell,r]\) with \(\ell<r\) and let
\(m=(\ell+r)/2\). For an edge with projected endpoints \(u,v\), put
\[
 \delta(u,v)=\mathbf 1_{u\leq m}-\mathbf 1_{v\leq m},
 \qquad
 \rho(u,v)=\frac{\delta(u,v)}{v-u},
\]
taking \(\rho=0\) if \(u=v\). For \(x\in[\ell,r]\), assign to the two
endpoints of the edge the weights \(\rho(u,v)(v-x)\) and
\(\rho(u,v)(x-u)\). For a crossing edge these are the signed
interpolation weights at \(x\), with sign given by its direction.
Edges staying on one side contribute zero.

After adding the contributions incident to each vertex in one chain,
the total weight at each vertex is nonnegative. The least and greatest
abscissas at the two ends permit only forward crossings there. For an
interior vertex, let \(u,v,w\) be the abscissas of its predecessor, itself,
and its successor. Here \(u\leq w\). Whenever an incident edge crosses
backwards, the other incident edge crosses forwards. If
\(u,w\leq\ell<r\leq v\), the combined weight is
\[
 \frac{x-u}{v-u}+\frac{w-x}{v-w}
 =\frac{(w-u)(v-x)}{(v-u)(v-w)}\geq0.
\]
If \(v\leq\ell<r\leq u,w\), it is
\[
 \frac{x-u}{u-v}+\frac{w-x}{w-v}
 =\frac{(w-u)(x-v)}{(u-v)(w-v)}\geq0.
\]
The remaining weights are sums of nonnegative forward contributions.
For each edge the weights sum to \(\delta(u,v)\), and their weighted
abscissas sum to \(x\delta(u,v)\). The indicator differences telescope
along the padded chain to one. Thus the weighted point is a convex
combination of chain vertices with abscissa \(x\). Write
\(H_i(x)\) for its ordinate for chain \(Q_i\) in this slab.
In particular the four points of ordinates
\(H_1(\ell),H_1(r),H_2(r),H_2(\ell)\) in that order belong to
\(K\cap\{\ell\leq x\leq r\}\). Their signed area is
\begin{equation}
 \label{eq:slab-area}
 \frac{r-\ell}{2}
 \bigl(H_2(\ell)+H_2(r)-H_1(\ell)-H_1(r)\bigr).
\end{equation}
Lemma~\ref{lem:short-area} bounds this by the area of that part of \(K\).
The slab interiors are disjoint and the vertical boundary lines have planar
measure zero.

To identify the sum of \eqref{eq:slab-area}, consider one edge with projected
endpoints \(u,v\) and ordinates \(y_u,y_v\).
For \(u\ne v\) let \(X(t)\) be \(t\) clipped to the interval with
endpoints \(u,v\), and let \(Y(t)\) be the linear interpolation of the
ordinates at \(X(t)\). Define
\[
 F(t)=\operatorname{sgn}(v-u)
       \frac{(X(t)-u)(y_u+Y(t))}{2}.
\]
For \(u=v\) take \(F=0\). On each slab, \(F(r)-F(\ell)\) is the
edge's signed trapezoid contribution. Indeed, if the edge crosses the
slab this follows from linear interpolation, and otherwise \(F\)
is constant there. Summing over slabs telescopes to
\((v-u)(y_u+y_v)/2\). Summing next over the chain gives
\[
 T(Q)=\frac12\sum_{j=0}^{m-1}
      (x_{j+1}-x_j)(y_j+y_{j+1}).
\]
The determinant identity
\[
 A(Q)=\tfrac12(x_m y_m-x_0y_0)-T(Q)
\]
now shows that the sum of \eqref{eq:slab-area} equals
\(T(Q_2)-T(Q_1)=A(Q_1)-A(Q_2)\). Interchanging the two chains proves
the absolute bound.
\end{proof}

In the formal proof the coordinates can both be left unscaled by using
\(x=\langle d,q\rangle\) and \(y=\det(d,q)\). The determinant scale
\(\|d\|^2\) is then retained in the slab calculation and cancels from
the final identity. Each slab bound uses only the signed quadrilateral
inequality. In particular, ties in a projection and backwards edges
are both covered.

\subsection{Independent supporting points on the edges of an inscribed polygon}

\begin{lemma}[Mixed area]
\label{lem:independent-supports}
Let \(K\) be convex. For \(n\geq3\) take distinct vertices
\(v_0,\ldots,v_{n-1}\in K\) in cyclic order and put \(e_i=v_{i+1}-v_i\)
with indices modulo \(n\). Suppose that for every edge all the other
vertices are strictly to its left. Let each \(X_i\in K\) be chosen
independently. Then
\[
 \sum_{i=0}^{n-1}\det(X_i,e_i)\leq 2|K|.
\]
\end{lemma}

\begin{proof}
Write \(J(x,y)=(-y,x)\). We use the finite sets
\(R=\{v_i\}\) and \(D=R\cup\{X_i\}\).
A common translation does not change the left hand side, since
\(\sum_i e_i=0\). Place the origin at a vertex of \(R\), so that
\(0\in D\). Each point of both sets still belongs to the translated
convex container, whose area is \(|K|\).

Sweep the outward normal counterclockwise along the boundary of a diamond.
For \(0\leq t\leq4\) let
\[
 \nu(t)=
 \begin{cases}
 (1-t,t),&0\leq t\leq1,\\
 (1-t,2-t),&1\leq t\leq2,\\
 (t-3,2-t),&2\leq t\leq3,\\
 (t-3,t-4),&3\leq t\leq4.
 \end{cases}
\]
The adjoining formulas agree. All four slopes satisfy
\(\det(\nu,\nu')=1\) on their respective intervals.
Use breakpoints at the integers and at all parameters within each
interval at which two distinct points of \(D\) have equal projection
on \(\nu(t)\). There are finitely many such parameters. On a quarter
interval the projection difference is affine in \(t\), and it cannot
vanish identically for distinct points because the normal and its
slope span the plane.

For each of \(R,D\), choose its maximizing point on each open interval
between successive breakpoints. The maximizer is unique and constant
there because a change would require equality of two projections.
At a breakpoint the two neighboring choices both maximize the
projection, by continuity. Identify parameters \(0\) and \(4\) to obtain two closed walks. At each breakpoint write
\(p,q\) for the incoming choices in \(R,D\), and write \(e,f\) for
their respective increments.

For either increment \(g\), one has \(\langle \nu,g\rangle=0\) at the
breakpoint because its two endpoints maximize the same projection.
On the interval immediately after the breakpoint the outgoing endpoint
does at least as well as the incoming endpoint. Therefore
\(\langle \nu',g\rangle\geq0\) for the slope of that interval.
Since \(\det(\nu,\nu')=1\), these two comparisons give
\(g=\lambda J\nu\) for some \(\lambda\geq0\).
Consequently \(\det(e,f)=0\), and
\[
 \det(p+e,q+f)-\det(p,q)=\det(p,f)-\det(q,e).
\]
The left hand side telescopes over the entire sweep, giving
\begin{equation}
 \label{eq:synchronized-support}
 \sum_{\mathrm{breakpoints}}\det(q,e)
   =\sum_{\mathrm{breakpoints}}\det(p,f)
   \leq\sum_{\mathrm{breakpoints}}\det(q,f).
\end{equation}
The inequality uses \(p\in D\), the maximizing property of \(q\)
there, and \(\det(z,f)=\lambda\langle\nu,z\rangle\) for the
nonnegative multiplier of \(J\nu\) in \(f\).

Each edge \(v_i\to v_{i+1}\) of the inscribed polygon occurs among the
increments \(e\). Its outward normal is parallel to \(-Je_i\), with
a unique representative \(\nu(t)\) for \(0\leq t<4\). At that direction
the two endpoints tie, and the strict left-side property puts every
other vertex strictly below them in normal projection. On both adjacent
intervals the derivative of \(\langle\nu,e_i\rangle\) is strictly
positive, since \(e_i\) is a positive multiple of \(J\nu(t)\) and
each adjacent slope satisfies the determinant identity. Thus the
maximizer in \(R\) changes from \(v_i\) to \(v_{i+1}\) at this
breakpoint. The same argument uses the interval ending at \(4\) when
the representative is \(0\). Distinct edges correspond to distinct
increments since their starting vertices are distinct.
For its associated support point \(q\in D\),
\(\det(X_i,e_i)\leq\det(q,e_i)\) by the maximizing property.
Every other term on the left hand side of \eqref{eq:synchronized-support} is nonnegative,
since \(0\in D\) and its increment is a nonnegative multiple of \(J\nu\).
It follows that the desired sum is bounded by the right hand side of
\eqref{eq:synchronized-support}.

Finally \(\sum\det(q,f)\) is the doubled signed area of the closed
support walk in \(D\). Along the part of the sweep from \(0\) to \(2\)
the ordinate of \(\nu\) is nonnegative, so the horizontal increments
of the walk are nonpositive. Along the rest of the sweep they are
nonnegative. Split the walk at the two indicated breakpoints and
reverse the first chain. This gives two horizontally nondecreasing
chains with common endpoints in \(K\), including any tied projected
levels. Lemma~\ref{lem:two-step-area} bounds their signed area
difference by \(|K|\). Its doubled version gives the desired bound
on \(\sum\det(q,f)\).
\end{proof}

The finite set \(D\) depends only on the vertices and the selected
points. The argument works inside any convex container of these
points. If the edge cycle consists of a segment traversed in both
directions, its two terms combine to a determinant of that segment
and the difference of the two selected points. The quadrilateral
identity in Lemma~\ref{lem:short-area} gives the same bound for that case.

\subsection{Enlargement and scaled model points}

A model vertex with coordinate error at most \(2/G\) in each coordinate
is in \(K=P+[-2/G,2/G]^2\). For completeness, let \(w_x,w_y\) be the
coordinate widths of a compact convex set \(P\), and let the rectangle
of errors have half-widths \(d_x,d_y\geq0\). A nonempty horizontal slice
of \(P\) is a compact interval. Its length increases by \(2d_x\) under
horizontal sweeping, while the height of the projection remains
\(w_y\). The increase in area is bounded by \(2d_x w_y\) by integration
of the lengths. Vertical sweeping then contributes at most
\(2d_y(w_x+2d_x)\), since the horizontal projection may have grown
by \(2d_x\). The proof also applies when only enclosing coordinate
intervals are available, using their sizes in place of the exact widths.
With \(d_x=d_y=2/G\), the increase in doubled area is at most
\[
 \frac{8(w_x+w_y)}{G}+\frac{32}{G^2}.
\]
The formal calculation uses only \(P\subseteq[-1,1]^2\), which
follows from~\eqref{eq:diam} and the position of \(L\). Thus the last
expression is bounded by \(32/G+32/G^2<40/G\), yielding the common
doubled area budget \(B\).

A chart sweep uses the integer affine point data \(b_v,J_{v,k}\) for
each original model vertex \(v\). Its physical location is
\[
 p_v(z)=\frac{1}{G}\left(b_v+\sum_kJ_{v,k}z_k\right).
\]
In a sweep input box \(l_k\leq Gz_k\leq h_k\), write
\begin{equation}
 \label{eq:chart-normalization}
 G z_k=\frac{l_k+h_k+(h_k-l_k)\xi_k}{2},
 \qquad |\xi_k|\leq1.
\end{equation}
If \(l_k=h_k\), one can take \(\xi_k=0\).
Set \(S=2G^2\) and \(\lambda=8S\). The stored affine polynomial
point for an original vertex is exactly \(\lambda p_v(z)\).
It is obtained by substituting \eqref{eq:chart-normalization} and clearing the common
denominator \(2G^2\), then multiplying by eight.

When an entry calls for the additional vertex determined by the ordered
pair \((v,w)\), its physical position is
\((7p_v(z)+p_w(z))/8\). Both points are in \(K\) and the
coefficients are nonnegative with sum one, so the new point belongs to
\(K\). In the scaled list its coordinates are the corresponding integer
affine combination \(7S p_v(z)+S p_w(z)\). All the points used in every
shoelace row of the sweep are therefore contained in the same convex set.

\subsection{Area rows and certified contractions of a chart box}
\label{sec:chart-contractions}

A sweep row is a positively weighted sum of polygon inequalities.
A polygon with three or four points uses
Lemma~\ref{lem:short-area}. For a longer cycle the witness specifies an
integer direction, a rotation of the cyclic order, and a cut vertex.
This produces a forward chain and a reversed complementary chain.
The checker tests their common endpoints and requires that the
projection difference between every vertex and the vertex two steps
ahead is nonnegative on the entire input box. For each comparison,
a lower bound comes from the affine polynomial for the projection
difference in the unit box \(|\xi_k|\leq1\). The scaling factor
\(\lambda\) is positive, so the integer-scaled comparison gives the
same sign in the physical configuration. The signed shoelace sum of
the original cycle is the difference of the two chain sums, with the
reversal on the complementary chain accounting for the subtraction.
Lemma~\ref{lem:two-step-area} applies even if a single edge projection
decreases or two successive levels coincide.

If \(F_j(\xi)\) is the sum of the cyclic determinants of one polygon
in the scaled coordinates, then
\[
 F_j(\xi)-B\lambda^2\leq0.
\]
This is the doubled area bound multiplied by \(\lambda^2\).
The constant \(B\lambda^2\) is an integer. The weights \(w_j\) in
a sweep row are positive integers, so its combined polynomial
\[
 P(\xi)=\sum_j w_j\bigl(F_j(\xi)-B\lambda^2\bigr)
\]
is nonpositive at every feasible point in the input box.
The same argument allows an area estimate formed by independent
support points as in Lemma~\ref{lem:independent-supports}. The chart
sweeps use the polygon inequalities above.

Write an integer polynomial as \(Q=q_0+\sum_{m\ne1}q_m m\), after
collecting equal monomials. The checker uses
\[
 \operatorname{lo}(Q)=q_0-\sum_{m\ne1}|q_m|.
\]
Every monomial has absolute value at most one in the unit box.
Therefore \(Q(\xi)\geq\operatorname{lo}(Q)\). A row marked with axis
zero excludes the entire input box when \(\operatorname{lo}(P)>0\).
For chart entries originally justified by a fan, the witness uses
two projected paths as above. The center exclusions use the cyclic
order of the center convex hull as a polygon witness. The row is
verified in the full physical box by its polynomial lower bound,
as for any other axis-zero row.

For a coordinate row, let \([l,h]\) be its input interval in the
integer scale, let \(\sigma=1\) request a lower bound and
\(\sigma=-1\) request an upper bound, and set
\[
 M=64\cdot10^9\cdot(2G)G^2,
 \qquad
 L_\sigma=\operatorname{lo}\bigl(P+\sigma M(h-l)\xi_k\bigr).
\]
The affine correction is included before applying the polynomial
lower bound. Since \(P(\xi)\leq0\), it follows that
\(L_\sigma\leq\sigma M(h-l)\xi_k\). Substitution into the normalized
coordinate relation therefore gives
\[
 \sigma G z_k\geq\frac{\sigma M(l+h)+L_\sigma}{2M}.
\]
The checked integer endpoint is
\[
 E_\sigma=\sigma\left\lfloor
              \frac{\sigma M(l+h)+L_\sigma}{2M}
             \right\rfloor .
\]
For \(\sigma=1\) the checker raises the lower endpoint to
\(\max(l,E_1)\). For \(\sigma=-1\) it lowers the upper endpoint to
\(\min(h,E_{-1})\). The floor rounds in the outward direction in
both cases. The check also covers degenerate intervals. Every row of
a sweep uses the same incoming box in its polynomial evaluation.
Taking the intersections of all the derived intervals then preserves
every feasible point. A reversed pair of endpoints proves emptiness.

There is a final contraction from the circle relation for each rotation.
Write \(s\) for the sine coordinate and \(c\) for the cosine-minus-one
coordinate. They satisfy
\[
 s^2+(1+c)^2=1,\qquad 1+c\geq0.
\]
When \(|s|\leq1/5\), it follows that \(49/51\leq1+c\leq1\).
Indeed, \((1+c)^2\geq24/25>(49/51)^2\), and \(1+c\) is
nonnegative. From \(c(2+c)=-s^2\) we get
\[
 -\frac{51}{100}s^2\leq c\leq-\frac12 s^2 .
\]
For the current sine interval \([l,h]\), let
\(L=\max(0,l,-h)\) and \(U=\max(-l,h)\). Then
\(L\leq |Gs|\leq U\). The guard \(5U\leq G\) implies the
required sine bound. A new interval for the scaled cosine coordinate
\(Gc\) is consequently
\[
 \left[
 \left\lfloor\frac{-51U^2}{100G}\right\rfloor,
 -\left\lfloor\frac{L^2}{2G}\right\rfloor
 \right].
\]
The checker intersects it with the current cosine interval. A sweep
with no area row still carries out this contraction.

The Lean sweep interface distinguishes a rejected witness, a verified
empty domain, and a verified successor box. Its soundness theorem
shows that a point satisfying the original containment, circle
relations, and area budget belongs to the returned successor box.
For an empty-domain result those hypotheses imply a contradiction.
Repeated sweep steps can therefore be composed on a tree. A split
replaces one interval by its two closed halves meeting at the chosen
integer cut, so the children cover the post-sweep box. A surviving
leaf stores the resulting physical box for the subsequent root
certificate. The chart data record 106 initial boxes and 59,490 nodes,
with 3,789 excluded leaves and 26,009 surviving root boxes. The
coverage argument depends on the verified splits and contractions along
the paths and the matching physical boxes at the surviving leaves.

%% file: prices.tex
\section{Excluding a box of placements}\label{sec:pricing}

\subsection{Polynomial certificates}

Let \([l_i,h_i]\) be the integer intervals of a physical box returned
by the chart calculation. Write its physical coordinates as
\[
  s_i(z)=\frac{l_i+h_i+(h_i-l_i)z_i}{2G},
             \qquad -1\leq z_i\leq1 .
\]
This convention covers a singleton interval as well. We use twelve
variables for the three groups in~\eqref{eq:affine}. Four more
variables suffice when an extra arc is modelled explicitly.

For an integer polynomial \(f=\sum_\nu c_\nu z^\nu\) define
\[
   \low(f)=c_0-\sum_{\nu\ne 0}|c_\nu|,\qquad
   \high(f)=c_0+\sum_{\nu\ne 0}|c_\nu|.
\]
These are valid bounds on the unit cube, even if a monomial contains
the same variable several times. We refer to a necessary inequality
\(f_j(z)\leq0\) as a row. A row in the data identifies a geometric
construction and its operands. The checker rebuilds its coefficients.

\begin{lemma}[Exclusion and endpoint bounds]\label{lem:prices}
Let \(F=\sum_j w_j f_j/d_j\) with \(w_j\geq0\) and \(d_j>0\).
If \(\low(F)>0\), no point of the cube satisfies all the rows.
For any \(\sigma\in\{-1,1\}\) and \(a>0\) every feasible point satisfies
\[
  \sigma z_i\ \geq\ \low(F+a\sigma z_i)/a .
\]
\end{lemma}
\begin{proof}
At such a point \(F(z)\leq0\). The first assertion follows from
\(F(z)\geq\low(F)\). For the second, add \(a\sigma z_i\) to both
sides of \(F(z)\leq0\) and bound the left side below.
\end{proof}

The checker clears denominators by a positive common multiple.
A frequent choice of \(d_j\) is the largest absolute coefficient in
the row. A zero divisor invalidates the test. For a coordinate
contraction we transform the resulting endpoint back to the physical
scale, rounding outwards. Any later inequality using the contracted
range must be justified with the bounds available at that step.
The test is stronger than adding the individual interval lower bounds
when coefficients cancel. Nothing in Lemma~\ref{lem:prices} requires
optimality of the weights.

Besides the area inequalities of Section~\ref{sec:continuous-area},
the rows use the circle relation, taken with either sign, and bounds
on linear projections of a circle arc. For instance, on a closed arc
the minimum projection on a nonzero vector \(a\) occurs at an endpoint
or at the unit vector in direction \(-a\), if present. Keeping the
unit-circle equality avoids treating the sine and cosine as independent
in the final polynomial. Other rows follow by multiplying signed
bounds. For example, if \(u,v\geq0\) then \(-uv\leq0\), and
\(-(\lambda_0+\sum_i\lambda_i z_i)^2\leq0\) holds for any integer
coefficients. These operations can exploit a nearly singular quadratic
form without relying on numerical tests of positive semidefiniteness.

\subsection{Eliminating translation with three contacts}\label{sec:three}

Consider a counterclockwise inscribed polygon with vertices \(p_i\),
edges \(e_i=p_{i+1}-p_i\), and unnormalized outward normals
\(n_i=((e_i)_y,-(e_i)_x)\). For \(X_i\in K\),
Lemma~\ref{lem:independent-supports} gives
\[
                 \sum_i n_i\cdot X_i\leq B .
\]
We explain how to choose the \(X_i\) without introducing a translation
variable for an extra arc. Give every edge the same weight \(c>0\).
Initially put the whole weight of edge \(i\) at its starting point
\(p_i\). Replacing an amount \(\beta\geq0\) by a point \(Y\in K\)
changes the left side of the scaled inequality by
\(\beta n_i\cdot(Y-p_i)\). The inequality stays valid when the total
amount replaced on every edge is at most \(c\). Indeed, after division
by \(c\) the point on each edge is a convex combination of points in
\(K\). The baseline row is \(c(\sum_i n_i\cdot p_i-B)\leq0\).

Direct replacements can use already modelled vertices. A triple
replacement selects three vertices \(u_j\), with repetition allowed,
from the \emph{same} extra arc
at the \emph{same} rotation \(R\) and translation \(s\). For three
distinct edge slots, relabelled \(1,2,3\), put
\[
 \lambda_1=\det(n_2,n_3),\qquad
 \lambda_2=\det(n_3,n_1),\qquad
 \lambda_3=\det(n_1,n_2).
\]
The checker requires \(\low(\lambda_j)>0\) and uses the constant
\(C=\max_j\high(\lambda_j)\). With multiplier \(m>0\), replace
\(m\lambda_j/C\) units of weight on the corresponding edge by
\(Y_j=Ru_j+s\). The sum of changes from this triple is
\begin{equation}\label{eq:triple}
 \frac mC\sum_{j=1}^3 \lambda_j n_j\cdot(Ru_j-p_j),
\end{equation}
since the planar determinant identity
\(\sum_j\lambda_j n_j=0\) cancels the common translation. In
particular, a common change of the origin used to describe the \(u_j\)
does not affect~\eqref{eq:triple}. The normals may depend on \(z\).
For each edge we add the direct weights and
\(m\high(\lambda_j)/C\) for every triple using that edge. Requiring the
sum to be at most \(c\) proves the budget simultaneously for the whole
box. Distinct triples may share an edge. Multipliers of other valid
rows can now be added to the resulting single inequality.

\subsection{One inequality over a rotation interval}

Use \(q\pi/2+2\arctan t\) for quadrant \(q\in\{0,1,2,3\}\). A cell \((q,i,k)\) has
\[
 N=2^k,\qquad 0\leq i<N,\qquad i/N\leq t\leq(i+1)/N.
\]
After removing the quarter turn, the rotation is specified by
\((1-t^2,2t)/(1+t^2)\). Multiplying the combined row by
\(N^2(1+t^2)>0\) therefore gives a polynomial of degree at most
two in \(t\). The same factor must multiply the angle-independent
terms as well.

Set \(x=Nt-i\) and use the basis \((1-x)^2,2x(1-x),x^2\). For
the pairs \((a,b)=(i,i),(i,i+1),(i+1,i+1)\), the corresponding
coefficients of the scaled cosine numerator, sine numerator and
denominator are, respectively,
\[
        N^2-ab,\qquad N(a+b),\qquad N^2+ab .
\]
These formulas follow by expanding \(t=(i+x)/N\). Each resulting
coefficient of the combined row is a polynomial in the physical
box variables. The checker tests that all three have strictly positive
lower bounds. Since the basis is nonnegative and sums to one, this
contradicts the row at every angle in the closed cell. There is no
need to enclose the rotation by a rectangle in this test.

\paragraph{A reproducible example.}
Consider zero-based root \(23\,975\) in chart 44. Its two contraction
stages verify nine and five endpoints. The polygon uses the vertex
indices \((0,2,1,5)\), in order, and the extra arc is \code{W2}.
For the first cell \((0,0,1)\) take \(c=1\,223\,110\,734\,517\).
One triple with \(m=10^{12}\) uses the first three edges and the
extra vertices \((0,3,2)\) in traversal indexing. Its three
Bernstein triples (cosine, sine, denominator) are
\((4,0,4),(4,2,4),(3,4,5)\).
The accompanying script \code{paper/worked.py} starts at the stored
root box. It redoes both contractions and all 18 angular cells by
rational arithmetic. Put \(h_{ab}=N^2+ab\). In physical units,
divide each combined coefficient by \(c h_{ab}\). For the integer
sum, divide by \(M_0 S^2 c h_{ab}\), where \(S=2G^2\) is the
coordinate scale and \(M_0\) clears the row denominators. The script
keeps fractions and omits \(M_0\).
The smallest of the 54 resulting lower bounds lies strictly between
\(0.0001390146243\) and \(0.0001390146244\). It is the last
coefficient in cell \((1,6,3)\). This number measures a polynomial
contradiction on one box only. Figure~\ref{fig:margins} displays
all eighteen cells.

\begin{figure}[!htb]
\centering
\input{margins}
\caption{Cell minima on a log scale. The lowest bar marks \((1,6,3)\).
Each bound holds across its cell since the normalized row is a convex
combination with weights proportional to the Bernstein basis functions
times \(h_{ab}\).}
\label{fig:margins}
\end{figure}

\subsection{Retaining the translation in four more variables}

On the remaining cells a more local description is useful. Let \(p,q\)
now denote the endpoint unit vectors of a cell in counterclockwise
order. Write
\[
 h=\tfrac12(p+q),\quad f=\tfrac12(q-p),\quad
 H=\|h\|^2,\quad R=\|f\|^2,\quad d=\frac{R}{4H}.
\]
We have \(h\perp f\), \(H+R=1\) and \(0<R\leq H\), since each cell
has positive angular length at most \(\pi/2\).

\begin{lemma}[Chord coordinates]\label{lem:chord}
Every unit vector \(w\) on this arc admits the representation
\[
 w=h\bigl(1+d(1+\zeta)\bigr)+f\xi,\qquad
             |\xi|,|\zeta|\leq1,
 \qquad
 4\xi^2+2(1+\zeta)+d(1+\zeta)^2=4 .
\]
\end{lemma}
\begin{proof}
Relative to the midpoint direction \(h/\sqrt H\), the absolute
angular deviation is at most half the cell length. Thus the component
of \(w\) along \(f/\sqrt R\) is in \([-\sqrt R,\sqrt R]\) and the
component along \(h/\sqrt H\) is in \([\sqrt H,1]\). The coefficient
of \(h\) is in \([1,1/\sqrt H]\). Since
\[
       (1/\sqrt H-1)/d=\frac{4\sqrt H}{1+\sqrt H}\leq 2 ,
\]
it has the claimed form. Expanding \(\|w\|^2=1\) and using
\(R=4Hd\) gives the last equation.
\end{proof}

The coefficient of \(f\) follows the arc tangentially, whereas the
coefficient of \(h\) varies only to second order in its angular length.
Both components of every rotated extra vertex are affine in
\(\xi,\zeta\). The equation in Lemma~\ref{lem:chord} remains available
with either sign. We do not need the converse parameterization.

To see how the other two variables suffice, consider a single
coordinate axis. Write \(X_i,X_j\) for coordinates of two base
model points and \(Y_p,Y_q\) for coordinates of two rotated,
untranslated extra vertices. If \(s\) denotes the translation on
this axis, the width bound \(M\) implies
\[
        X_i-Y_q-M\leq s\leq X_j-Y_p+M.
\]
Here \(M=1.112208\) horizontally and \(M=B\) vertically. Take the
affine midpoint of these bounds and add a new unit variable times
a fixed rational radius. The radius is checked to be positive and
at least an upper bound for
\[
          M-\tfrac12(X_i-X_j+Y_p-Y_q).
\]
An actual placement always has this representation. Indices may
differ by coordinate and by cell. This yields a sixteen-variable box
with an affine list of points on which the mixed-area, chain, width
and algebraic rows can be evaluated.

\subsection{Narrow affine bands and their domains of validity}

A change of variables can remove a large cancellation from the final
polynomial. Suppose the rows \(f_j\leq0\) are valid on feasible points
of the original box. For each sign \(\sigma=\pm1\) verify
\begin{equation}\label{eq:band}
 \low\left(r+\sigma(z_i-A_i(z))+
             \sum_j\lambda_{\sigma j} f_j(z)\right)\geq0,
       \qquad \lambda_{\sigma j}\geq0,\quad r>0 ,
\end{equation}
where \(A_i\) is affine and independent of \(z_i\). On a feasible
point the sum of priced rows is nonpositive. Hence
\(\lvert z_i-A_i(z)\rvert\leq r\). We can write
\[
                 z_i=A_i(z)+r v_i,\qquad |v_i|\leq1 .
\]
Both the centre and the radius are rational data. A list of
substitutions uses each index at most once, and the centre of a later
one omits all earlier indices. Thus, for a feasible original point,
set \(v_i=(z_i-A_i(z))/r\) for the replaced coordinates and leave
the other coordinates unchanged. Substituting in reverse list order
recovers the original point. This proves the inclusion needed for
exclusion on the new cube.

There is a subtlety in this argument. The image of the new cube need
not be contained in the original box. A determinant sign certified
before the substitution may be used for the \emph{original feasible
point}, since the point is recovered exactly. It need not hold for
every point of the larger image. In particular, an inscribed polygon
of base points can be checked for convexity on its original box while
the supporting points in the mixed-area row are evaluated in the new
variables. The proof checks agreement of the two evaluations on the
recovered point. Other order tests that depend on newly derived
endpoints use only bounds already proved in their own coordinates.
The final positive lower bound is taken on the whole new cube.

This last change of variables is used on only \(246\) angular leaves,
with \(1\,667\) pairs of tests~\eqref{eq:band}. Most leaves require no
such extra stage.

%% file: margins.tex
\begingroup\setlength{\unitlength}{1pt}\begin{picture}(409,102)\scriptsize
\put(30.000,19.000){\color{ink!35}\rule{0.450pt}{76.000pt}}
\put(30.000,10.000){\makebox(0,0)[]{\(0\)}}
\put(116.000,19.000){\color{ink!35}\rule{0.450pt}{76.000pt}}
\put(116.000,10.000){\makebox(0,0)[]{\(1\)}}
\put(202.000,19.000){\color{ink!35}\rule{0.450pt}{76.000pt}}
\put(202.000,10.000){\makebox(0,0)[]{\(2\)}}
\put(288.000,19.000){\color{ink!35}\rule{0.450pt}{76.000pt}}
\put(288.000,10.000){\makebox(0,0)[]{\(3\)}}
\put(374.000,19.000){\color{ink!35}\rule{0.450pt}{76.000pt}}
\put(374.000,10.000){\makebox(0,0)[]{\(4\)}}
\put(398.000,10.000){\makebox(0,0)[]{\(q+t\)}}
\put(30.000,19.000){\color{ink!30}\rule{344.000pt}{0.400pt}}
\put(25.000,19.000){\makebox(0,0)[r]{\(10^{-4}\)}}
\put(30.000,44.000){\color{ink!30}\rule{344.000pt}{0.400pt}}
\put(25.000,44.000){\makebox(0,0)[r]{\(10^{-3}\)}}
\put(30.000,69.000){\color{ink!30}\rule{344.000pt}{0.400pt}}
\put(25.000,69.000){\makebox(0,0)[r]{\(10^{-2}\)}}
\put(30.000,94.000){\color{ink!30}\rule{344.000pt}{0.400pt}}
\put(25.000,94.000){\makebox(0,0)[r]{\(10^{-1}\)}}
\put(30.500,19.000){\color{sea!18}\rule{42.000pt}{42.024pt}}
\put(30.500,60.224){\color{sea}\rule{42.000pt}{1.600pt}}
\put(73.500,19.000){\color{sea!18}\rule{4.375pt}{40.632pt}}
\put(73.500,58.832){\color{sea}\rule{4.375pt}{1.600pt}}
\put(78.875,19.000){\color{sea!18}\rule{4.375pt}{33.731pt}}
\put(78.875,51.931){\color{sea}\rule{4.375pt}{1.600pt}}
\put(84.250,19.000){\color{sea!18}\rule{9.750pt}{49.415pt}}
\put(84.250,67.615){\color{sea}\rule{9.750pt}{1.600pt}}
\put(95.000,19.000){\color{sea!18}\rule{9.750pt}{55.839pt}}
\put(95.000,74.039){\color{sea}\rule{9.750pt}{1.600pt}}
\put(105.750,19.000){\color{sea!18}\rule{9.750pt}{59.480pt}}
\put(105.750,77.680){\color{sea}\rule{9.750pt}{1.600pt}}
\put(116.500,19.000){\color{sea!18}\rule{42.000pt}{65.499pt}}
\put(116.500,83.699){\color{sea}\rule{42.000pt}{1.600pt}}
\put(159.500,19.000){\color{sea!18}\rule{9.750pt}{48.373pt}}
\put(159.500,66.573){\color{sea}\rule{9.750pt}{1.600pt}}
\put(170.250,19.000){\color{sea!18}\rule{9.750pt}{39.314pt}}
\put(170.250,57.514){\color{sea}\rule{9.750pt}{1.600pt}}
\put(181.000,19.000){\color{accent!18}\rule{9.750pt}{3.577pt}}
\put(181.000,21.777){\color{accent}\rule{9.750pt}{1.600pt}}
\put(191.750,19.000){\color{sea!18}\rule{9.750pt}{41.515pt}}
\put(191.750,59.715){\color{sea}\rule{9.750pt}{1.600pt}}
\put(202.500,19.000){\color{sea!18}\rule{42.000pt}{51.523pt}}
\put(202.500,69.723){\color{sea}\rule{42.000pt}{1.600pt}}
\put(245.500,19.000){\color{sea!18}\rule{42.000pt}{66.591pt}}
\put(245.500,84.791){\color{sea}\rule{42.000pt}{1.600pt}}
\put(288.500,19.000){\color{sea!18}\rule{20.500pt}{49.666pt}}
\put(288.500,67.866){\color{sea}\rule{20.500pt}{1.600pt}}
\put(310.000,19.000){\color{sea!18}\rule{20.500pt}{59.728pt}}
\put(310.000,77.928){\color{sea}\rule{20.500pt}{1.600pt}}
\put(331.500,19.000){\color{sea!18}\rule{9.750pt}{44.857pt}}
\put(331.500,63.057){\color{sea}\rule{9.750pt}{1.600pt}}
\put(342.250,19.000){\color{sea!18}\rule{9.750pt}{57.358pt}}
\put(342.250,75.558){\color{sea}\rule{9.750pt}{1.600pt}}
\put(353.000,19.000){\color{sea!18}\rule{20.500pt}{58.878pt}}
\put(353.000,77.078){\color{sea}\rule{20.500pt}{1.600pt}}
\end{picture}\endgroup

%% file: verification.tex
\section{Assembly of the certificate}\label{sec:replay}

\subsection{Keeping quantifiers in order}

Each physical root carries a chart index and the exact integer
endpoints reconstructed on the path to it. The witness for the root
first applies contractions valid for the four base arcs alone. If an
empty box or a contradiction is certified, this ends the calculation.
Otherwise the witness designates an extra arc, and the remaining
verification must work for its entire circle of possible rotations.
In particular, a contraction assuming an angle of the extra arc cannot
be inherited by all the other angles.

Identify a cell \((q,i,k)\) with the closed interval
\([q+i/2^k,q+(i+1)/2^k]\) in the concatenation of the four
quadrant parameters. The starting cells cover \([0,4]\).
In each quadrant a scan starts with covered endpoint zero. A cell may
extend this interval if its left endpoint does not exceed the current
endpoint. The proof requires coverage through one in each quadrant.
At a root we use either the triple construction or a collection of
trees on products of a physical box with an angle cell.

The children of an angular split have the same physical box and
angular indices \(2i,2i+1\) at level \(k+1\). A physical split has
the same angle on both sides and divides one coordinate interval
\([l,h]\) at \(\lfloor(l+h)/2\rfloor\), including the dividing
point in both children. The union of the child domains contains the
parent. Both descendants must pass, including any further splits.
In particular, summing the angular lengths of the final leaves
would be an invalid check when a physical split is present.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lrr@{}}
\toprule
Type of exclusion & Physical roots & Arithmetic terminals\\
\midrule
Empty after contraction & \(683\) & \(683\)\\
Ordinary inequality & \(23\,413\) & \(23\,413\)\\
Quadratic Bernstein test & \(390\) & \(7\,319\)\\
Chord coordinates, including product trees & \(1\,523\) & \(28\,463\)\\
\midrule
Total & \(26\,009\) & \(59\,878\)\\
\bottomrule
\end{tabular}
\caption{Disjoint counts from the packed certificate. The earlier
\(3\,789\) chart exclusions are separate. Five roots using the
Bernstein test require no triple replacement.}
\label{tab:checks}
\end{table}

The \(390\) Bernstein records use \(30\,867\) direct replacements and
\(8\,247\) triples. The five records with no triples explain the
base-only total \(683+23\,413+5=24\,101\) in
Table~\ref{tab:arcs}. Among the \(1\,523\) roots in chord coordinates,
\(748\) use at least one nontrivial product tree. In total \(1\,085\)
such trees have \(2\,722\) leaves. An illustrative case is zero-based
root \(25\,932\). After four preliminary stages, the proof for
\code{W926} closes 16 cells directly. The cells \((1,7,3)\)
and \((3,0,3)\) require two and seven leaves respectively, making
25 terminals for this one root.

\subsection{The exclusion argument}

Suppose all eleven arcs have been placed in a convex hull of area
at most \(b\). Normalization and the chart coverage of
Section~\ref{sec:atlas} place the configuration in a certified
initial box. By induction over the chart tree, every contraction
preserves the hypothetical point, every split retains it in at least
one child, and it cannot be in an excluded leaf. Hence it belongs to
a surviving root. The chart and the full physical box at that leaf
must agree with the corresponding entry in the root table.

The same induction over the physical contractions either gives a
contradiction or preserves the point in the box used for the angular
test. In the latter case the arc designated for that box is already
present in the hypothesized configuration. Its actual angle belongs
to a starting cell. The Bernstein calculation or the product tree for
this cell excludes the actual placement by Section~\ref{sec:pricing}.
This is a contradiction. The induction uses only necessary conditions
for placements. In particular no sufficiency assertion about the
linearized chart coordinates is needed.

\section{Why the lower bound is strict}\label{sec:strict}

It remains to rule out a sequence approaching \(b\) from above.
Suppose \(\mu(\cF)\le b\), and for \(n\geq0\) choose a configuration
with area at most \(b+1/(n+1)\). Normalize the segment \(L\).
The larger area bound 2 gives diameter at most \(16/\sqrt3\)
by the triangle-width argument. All the translation reference
points can be chosen in a fixed closed ball of radius 16. The
triangle and \(U\) use averages of vertices, \(C\) uses the midpoint
of its end chord, and the origins of the extra polygons are in their
convex hulls. Use bounded angle representatives, unit rotation
vectors for the extra arcs, and the two-element set of reflection
flags for \(C\). Compactness of this finite product gives a
subsequence with all vertices converging. Let \(P_\infty\) be the
hull of their limits.

Here is a direct area argument used in the formal proof. Write \(P_n\)
for the subsequence of hulls and \(c_n\) for the centre of its
equilateral triangle. Every \(P_n\) contains the closed disk of radius
\(1/100\) about \(c_n\). Fix \(0<a<1\). For all large \(n\),
each limiting vertex \(v\) has a corresponding vertex \(w\) of
\(P_n\) with \(\|v-w\|<(1-a)/(100a)\). Then
\[
 a v+(1-a)c_n
 =a w+(1-a)\left(c_n+\frac{a}{1-a}(v-w)\right)\in P_n.
\]
By convexity this gives \(aP_\infty+(1-a)c_n\subseteq P_n\).
Consequently \(a^2|P_\infty|\leq |P_n|\) for all sufficiently large
\(n\). Passing first to the limit in the upper bound for \(|P_n|\)
and then letting \(a\) tend to one shows \(|P_\infty|\leq b\).
Normalize the limit placement once more before imposing the
angular windows of Section~\ref{sec:atlas}. The resulting configuration
is excluded by Section~\ref{sec:replay}.
This proves Theorem~\ref{thm:main}. No normalized margin in a
polynomial test has been interpreted as a gap in physical area.

\clearpage
\section{Formal verification and reproducibility}\label{sec:verification}

The companion package uses Lean~4.33.1 with the Mathlib revision
specified in its manifest. It retains the definitions of unit arcs,
isometric containment and the area infimum from Keller's
repository~\cite{KellerCode}. The source files
\code{MoserWorm/Common/Defs.lean} and
\code{MoserWorm/Common/Area.lean} are included byte for byte.
Our file \code{Eleven.lean} provides four entry points in the
namespace \code{Eleven}. In each case the left side of the strict
inequality in Lean is \code{ENNReal.ofReal (301 / 1250 : $\mathbb R$)}.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Theorem & Infimum on the right\\
\midrule
\code{mu11\_gt\_24080} & Convex sets covering the eleven arcs\\
\code{hullArea\_gt\_24080} & Hulls of eleven independently placed arcs\\
\code{optimalArea\_gt\_24080} & \code{MoserWorm.optimalArea}\\
\code{variationArea\_gt\_24080} & Covers of all functions \([0,1]\to\R^2\) of variation at most one\\
\bottomrule
\end{tabular}
\end{center}

The first two infima agree. Any admissible hull is itself convex and
covers all eleven arcs. Conversely, an admissible convex set contains
a corresponding hull by convexity. The last two conclusions follow
by restrictions of the family to be covered.

\paragraph{Separating computation from soundness.}
The search may propose splits, polygon orders, row indices, weights
and coordinate changes. None of its numerical objective values are
assumed correct. The Lean development proves implications from
successful Boolean checks to geometric exclusion. The checks use
integers and rationals and read compact JSON tables. An invalid
instruction and a verified empty domain are distinct outcomes.
In particular, exhausting the recursion budget cannot certify a
branch. The root table is indexed by physical box as well as by
chart. Each table page certifies an interval of indices, and adjacent
intervals are concatenated by a theorem. The 10 chart pages and 57
exclusion pages therefore need no external assumption that their
subsets cover the required indices.

\paragraph{Trust and audit.}
The checks use \code{native\_decide}. This choice makes the Lean
compiler and the evaluation of native code part of the trust
assumptions. The expected dependency list for each theorem contains
\code{propext}, \code{Classical.choice}, \code{Quot.sound} and 73
native evaluation declarations. Of the latter, 67 cover the pages,
five concern the atlas and trigonometric bounds, and one checks the
size of the root table. \code{LowerAudit.lean} checks the four closed
signatures and reports all dependencies by name. The replay program
compares the lists with the expected names, then invokes
\code{leanchecker} once on the whole project. This separately
rechecks declarations in the compiled modules. It does not
recompute the native decisions. A fresh build from the source tables
is thus an important part of reproduction.

\paragraph{Reproduction.}
The companion repository
\href{https://github.com/phainon-commits/moser-worm-eleven-lower}{\code{phainon-commits/moser-worm-eleven-lower}}
includes the source modules, compressed tables, pins, file hashes,
build driver and control cases. See the accompanying README for the
commands. The separate script \code{paper/census.py} reconstructs
Tables~\ref{tab:arcs} and~\ref{tab:checks} from the compressed input
and checks the indexing of the chart and product trees. This is a
structural check. The inequalities are checked in the Lean build.

\paragraph{AI assistance, authorship, and scope of verification.}
OpenAI models assisted throughout this project with mathematical
development, numerical search, certificate generation and conversion,
Lean~4 formalization, verification scripting, testing, and English
exposition. The human author initiated and directed the project,
selected the problem and verification standards, managed the public
Lean~4 replay and audit workflow, and takes full responsibility for
this submission. AI systems cannot take scholarly responsibility and
are not listed as authors.

The mathematical claims of Theorem~\ref{thm:main} do not rest on
trusting the AI-generated prose or search code: all four top-level
inequalities in \code{Eleven.lean} are formally checked in Lean~4.33.1
against the unmodified definitions of~\cite{KellerCode}, audited for
closed signatures and transitive axiom dependencies by
\code{LowerAudit.lean}, and replayed from scratch in public GitHub
Actions runs of the companion repository.
The remaining trust boundary is explicitly limited to Lean's kernel,
Mathlib's definitions of convexity and Lebesgue measure, and the
\code{native\_decide} compiler and evaluation mechanism for the 73
named computational declarations listed in the audit. This manuscript
and the supplementary scripts have not undergone formal peer review.

\subsection*{Snapshot identification}
The following SHA-256 digest identifies the accompanying \code{lean/manifest.json}.
\begin{center}
{\footnotesize\ttfamily 8e0d3d17f97cbb3179eeb652e19b6972a279ec3c1dd20ce9e89e5097db20f69a}
\end{center}
The manifest binds each module to its source bytes, embedded tables
and transitive local imports. It also specifies Mathlib commit
\code{0df444a360eaa60ab8c11dca51a86af692955474}. The manifest
identifies inputs only. Successful verification additionally requires
the build, the signature and dependency checks, and kernel replay.